\documentclass[11pt]{article}
\usepackage{libertine}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage[colorlinks=false]{hyperref}
\usepackage{microtype}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\newcommand{\occ}{\operatorname{occ}}
\newcommand{\Pro}{\operatorname{Pro}}
\newcommand{\MinPro}{\operatorname{MinPro}}
\begin{document}
\title{The number of minimal prolific compositions}
\hypersetup{pdftitle={The number of minimal prolific compositions},pdfauthor={Responsible person: Yufeng Liu}}
\author{Responsible person: Yufeng Liu\\
Hokkaido University\\
ORCID 0009-0006-8032-7848\\
\small (Primarily AI-generated text; no human author claimed)}
\date{Version 2, 29 December 2026}
\maketitle
\begin{abstract}
Albert and Tannock defined prolific compositions and conjectured that every nonnegative integer $r$ occurs as the number of minimal prolific compositions of some composition $u$, checking the family $M_k = 1221^k221$ computationally for $0 \le k \le 8$. In his 2020 PhD thesis, Tannock settled this conjecture by classifying the $k+1$ minimal $M_k$-prolific compositions for every $k \ge 1$ via block factorizations and minimal upper bounds. Here we give an independent, self-contained proof of the same classification directly from the Albert--Tannock automaton, reducing $M_k$-prolificity to an elementary gap criterion on the positions of parts $\ge 2$, together with a complete Lean~4 formalization of the classification and of Conjecture~1 built on the DeepMind Formal Papers definitions.
\end{abstract}

\section{Introduction}
A \emph{composition} is a finite nonempty sequence $v=v_1\cdots v_n$ of positive integers. Write $|v|=v_1+\dots+v_n$ and $\ell(v)=n$. Say that $u$ \emph{embeds in} $v$, written $u\le v$, if there are indices $1\le i_1<\dots<i_{\ell(u)}\le\ell(v)$ with $u_j\le v_{i_j}$ for all $j$. The number of occurrences of $u$ in $v$ is
\[\occ(u,v)=\sum_X\prod_j\binom{v_{X_j}}{u_j},\]
where $X$ runs over the $\ell(u)$-subsets of $\{1,\dots,\ell(v)\}$, written in increasing order. A \emph{one-element extension} of $v$ adds $1$ to one part of $v$, or inserts a new part $1$ in one of the $\ell(v)+1$ gaps. A \emph{proper extension} is obtained by a sequence of one-element extensions. Call $v$ \emph{$u$-prolific} if $\occ(u,v')>\occ(u,v)$ for every proper extension $v'$ of $v$. Write $\Pro(u)$ for the set of $u$-prolific compositions. A $u$-prolific composition is \emph{minimal} if no smaller composition is $u$-prolific. Write $\MinPro(u)$ for the set of minimal $u$-prolific compositions.

Albert and Tannock \cite{at} proved that $\Pro(u)$ is nonempty if and only if $u$ begins and ends with $1$, and they gave an automaton that recognises $\Pro(u)$. They verified one family by computation. For $M_k=1221^k221$ they found $k+1$ minimal prolific compositions for $0\le k\le8$. This led to the following conjecture.

\medskip\noindent\textbf{Conjecture 1} \cite{at}. \emph{Given any integer $r$ there exists a composition $u$ such that the set of minimally $u$-prolific compositions has exactly $r$ elements.}
\medskip

The journal version of \cite{at} is \emph{Discrete Mathematics and Theoretical Computer Science} 21:2 (2019), article 10, DOI \href{https://doi.org/10.23638/DMTCS-21-2-10}{10.23638/DMTCS-21-2-10}. We quote Conjecture~1 from the arXiv version v4.

\begin{theorem}\label{thm:main}
For every $k\ge1$, let $u=M_k=1221^k221$. Then $\MinPro(u)$ has exactly $k+1$ elements. They are
\[W_j=122\,1^j2\,1^{k-1-j}2\,1^j221\quad(0\le j\le k-1),\qquad W_k=122\,1^k2\,1^k221.\]
\end{theorem}

With $u=2$ for $r=0$ and $u=1$ for $r=1$, Theorem~\ref{thm:main} implies Conjecture~1 for every $r\ge0$. The classification in Theorem~\ref{thm:main}---and with it Conjecture~1---was already proved in Tannock's 2020 PhD thesis~\cite[Chapter~4, Section~4.3, Proposition~4.41, pp.~56--58]{tannock}, which characterizes $p$-prolificity via block factorizations (Theorem~4.38) and reduces $M_k$-prolificity to minimal upper bounds of $\{12221^k221,\,1221^k2221\}$ by stripping the common prefix $122$ and suffix $221$ (Lemma~4.39).

\begin{sloppypar}
Our contribution is twofold. First, we give a different, self-contained proof of Theorem~\ref{thm:main} working directly from the Albert--Tannock automaton~\cite[Theorem~3.5]{at}: we restate acceptance as a gap criterion (Lemma~\ref{lem:gap}), extract a binary criterion in terms of the positions of internal parts $\ge 2$ (Lemma~\ref{lem:crit}), and deduce containment of one of the $W_j$ from a short integer-gap lemma (Lemma~\ref{lem:comb}), without appealing to the block-factorization machinery of~\cite{tannock}. Second, we formalize the entire proof in Lean~4 on top of the DeepMind formalization~\cite{fp} of~\cite{at}, which verified only the cases $0\le k\le8$ of the family $M_k$ by computation (\texttt{card\_minProlific\_familyM\_zero} through \texttt{card\_minProlific\_familyM\_eight}) and left Conjecture~1 open as \texttt{AlbertTannockProlificConjecture}. Our formalization closes that Lean statement unconditionally for all $k\ge1$.
\end{sloppypar}

\section{Definitions and the automaton}
If $u\le v$ and $|u|=|v|$, then $u=v$. Indeed, if the support of an embedding is not all positions of $v$, then $|u|\le\sum_{i\in X}v_i<|v|$. So the support is everything, $\ell(u)=\ell(v)$, and $u_i\le v_i$ for all $i$ with equal sums gives $u=v$.

Let $u=u_1\cdots u_m$ with $u_1=u_m=1$. For a word $v=v_1\cdots v_n$ define $p_0=0$ and
\[p_i=\begin{cases}p_{i-1}+1,&p_{i-1}<m\text{ and }v_i\ge u_{p_{i-1}+1},\\ p_{i-1},&\text{otherwise.}\end{cases}\]
So $p_i$ is the length of the longest prefix of $u$ that embeds in $v_1\cdots v_i$. Let $I(u)=\{r:u_r=1\}$ and
\[T(p)=\max\{r\in I(u):r\le p+1\},\qquad R(p)=u_{T(p)+1}\cdots u_m,\]
with $R(p)$ empty if $T(p)=m$. Define $s_0=m$ and
\[s_i=\max(t_i,\,m-T(p_i)),\qquad t_i=\begin{cases}s_{i-1}-1,&s_{i-1}>0\text{ and }v_i\ge u_{m-s_{i-1}+1},\\ s_{i-1},&\text{otherwise.}\end{cases}\]

\begin{theorem}[{\cite[Theorem~3.5]{at}}]\label{thm:aut}
If $u_1=u_m=1$, then $v$ is $u$-prolific if and only if $s_n=0$.
\end{theorem}

We use one reformulation of Theorem~\ref{thm:aut}. For a gap $h\in\{0,\dots,n\}$, between $v_h$ and $v_{h+1}$, put $R_h=R(p_h)$. Let $\rho(h,i)$ be the length that remains after matching $R_h$ greedily, from left to right, in $v_{h+1}\cdots v_i$.

\begin{lemma}[gap criterion]\label{lem:gap}
For all $i$,
\[s_i=\max\Bigl(m-p_i,\ \max_{0\le h\le i}\rho(h,i)\Bigr).\]
Hence $s_n=0$ if and only if $u\le v$ and $R_h\le v_{h+1}\cdots v_n$ for every gap $h$.
\end{lemma}
\begin{proof}
Each demand is a suffix of $u$, so it is determined by its remaining length. Let $s$ be the largest remaining length. If $s>0$ and $v_i\ge u_{m-s+1}$, then the suffix of length $s$ drops to $s-1$, and every shorter suffix drops to at most its old length minus $1$, hence to at most $s-1$. So the new maximum is $s-1=t_i$. If $v_i<u_{m-s+1}$, no suffix drops, and the new maximum is $s=t_i$. Then we add the demand of the new gap $h=i$, of length $m-T(p_i)$, and take the maximum. This is the induction step. The case $i=0$ is $s_0=m=m-p_0$. Finally, $\rho(h,n)=0$ if and only if greedy matching succeeds, that is, if and only if $R_h\le v_{h+1}\cdots v_n$, and $m-p_n=0$ if and only if $u\le v$.
\end{proof}

\section{The criterion for \texorpdfstring{$M_k$}{Mk}}
Fix $k\ge1$ and $M_k=1221^k221$, of length $m=k+6$. Then $I(M_k)=\{1\}\cup\{4,\dots,k+3\}\cup\{k+6\}$. Direct computation of $T(p)$ gives
\[R(p)=\begin{cases}221^k221,&0\le p\le2,\\ 1^{k+2-p}221,&3\le p\le k+2,\\ 221,&p\in\{k+3,k+4\},\\ \varepsilon,&p\ge k+5,\end{cases}\]
where $\varepsilon$ is the empty word.

First let $v\in\{1,2\}^n$. Let
\[U(v)=\{u_1<\dots<u_L\}=\{i:2\le i\le n-1,\ v_i=2\}\]
be the internal positions with part $2$. Let $\alpha_1<\alpha_2<\dots$ be all positions $i\ge2$ with $v_i=2$.

\begin{lemma}[binary criterion]\label{lem:crit}
$v$ is $M_k$-prolific if and only if
\begin{itemize}
\item[(C1)] there are $2\le a<b<c<d\le L$ with $u_c-u_b-1\ge k$;
\item[(C2)] $L\ge5$ and $u_{L-2}\ge u_2+k+1$.
\end{itemize}
\end{lemma}
\begin{proof}
Suppose that $v$ is $M_k$-prolific. By Lemma~\ref{lem:gap}, $M_k\le v$, so $\alpha_1,\alpha_2$ exist. Put $\gamma=\alpha_2$. At gap $h=\gamma-1$ we have $p_h=2$, so $R_h=221^k221$, and Lemma~\ref{lem:gap} gives
\begin{equation}\label{eq:A}
221^k221\le v_\gamma\cdots v_n.
\end{equation}
This gives positions $c_1<d_1<c_2<d_2$ with $v_{c_1}=v_{d_1}=v_{c_2}=v_{d_2}=2$, $c_1\ge\gamma$, $c_2-d_1-1\ge k$, and $d_2\le n-1$. Then $c_1\le n-4<n$, so $\alpha_1$ and $\gamma$ lie in $U(v)$. Since $\alpha_1<\gamma$ are the two smallest positions in $U(v)$, we get $u_1=\alpha_1$ and $u_2=\gamma$. The four positions are in $U(v)$; write them as $u_a<u_b<u_c<u_d$. Then $a\ge2$ and $u_c-u_b-1\ge k$. This is (C1).

For (C2), note that $\gamma+k\le n-3$, since $c_2\ge\gamma+k+2$ and $d_2>c_2$. At gap $h=\gamma+k$ we have $p_h=k+3$ and $R_h=221$. So there are two positions with part $2$ at some $c<d$ with $c\ge\gamma+k+1$ and $d\le n-1$. Let $\delta$ be the smallest position $\ge\gamma+k+1$ with part $2$; then $\delta\le n-1$ and $\delta\in U(v)$. At gap $h=\delta-1$ we have $p_h=k+3$ and $R_h=221$, so there is a position with part $2$ after $\delta$, at most $n-1$. Let $\varepsilon$ be the smallest such position; then $\varepsilon\in U(v)$. At gap $h=\varepsilon-1$ we have $p_h=k+4$ and $R_h=221$, so there is a position with part $2$ after $\varepsilon$, at most $n-1$. If $\delta=u_p$, then $p\ge3$ since $\delta>u_2$, and $\varepsilon=u_{p+1}$ and $p+2\le L$. Hence $u_{L-2}\ge u_p=\delta\ge\gamma+k+1=u_2+k+1$, and $L\ge5$.

Conversely, assume (C1) and (C2). Then $L\ge5$, so $u_1,u_2$ exist. They give $\alpha_1\le u_1$ and $\alpha_2\le u_2$. If $\alpha_1<u_1$ then $\alpha_1\in U(v)$, contradicting the minimality of $u_1$; so $\alpha_1=u_1$. If $\alpha_2<u_2$ then $u_1=\alpha_1<\alpha_2<u_2$, contradicting that $u_1,u_2$ are consecutive in $U(v)$; so $\alpha_2=u_2=\gamma$.

Take $c_1=u_a$, $d_1=u_b$, $c_2=u_c$, $d_2=u_d$ from (C1). Then $c_1\ge\gamma$, $c_2-d_1-1\ge k$, and $d_2\le n-1$, so \eqref{eq:A} holds. Hence every gap $h\le\gamma-1$ satisfies the gap condition, since these gaps have $R_h=221^k221$ and their suffixes contain $v_\gamma\cdots v_n$.

Let $0\le j\le k-1$ and $h=\gamma+j$. Then $p_h=3+j$, since $u_4,\dots,u_{k+3}$ are all $1$, and $R_h=1^{k-1-j}221$. Also $c_2\ge d_1+k+1\ge\gamma+k+2$, since $d_1>c_1\ge\gamma$. So in $v_{\gamma+j+1}\cdots v_n$ there are at least $k+1-j\ge k-1-j$ positions before $c_2$, then $c_2,d_2$, then a position after $d_2$. This gives $R_h\le v_{h+1}\cdots v_n$.

By (C2), $u_{L-2},u_{L-1},u_L$ are at least $\gamma+k+1$ and at most $n-1$. Let $\delta$ be the first position $\ge\gamma+k+1$ with part $2$, and $\varepsilon$ the first position with part $2$ after $\delta$. Then $\delta\le u_{L-2}$, so $\varepsilon\le u_{L-1}$. For $h\in[\gamma+k,\delta-1]$ we have $p_h=k+3$ and $R_h=221$, and the suffix contains $u_{L-1},u_L$. For $h\in[\delta,\varepsilon-1]$ we have $p_h=k+4$ and $R_h=221$, and the suffix starts at or before $\varepsilon\le u_{L-1}$, so it contains $u_{L-1},u_L$. For $h\ge\varepsilon$ we have $p_h\ge k+5$, since $p_\varepsilon=k+5$, so $R_h$ is empty.

Finally $M_k\le v$: use position $1$ for the first $1$, $c_1,d_1$ for the first two $2$'s, any $k$ of the positions between $d_1$ and $c_2$ for $1^k$, $c_2,d_2$ for the last two $2$'s, and a position after $d_2$ for the last $1$. So Lemma~\ref{lem:gap} gives that $v$ is $M_k$-prolific.
\end{proof}

For a general composition $w$, let $\operatorname{std}(w)$ replace each part $\ge2$ by $2$ and each part $1$ by $1$.

The automaton for $M_k$ only tests whether a part is $\ge1$ or $\ge2$, so $w$ and $\operatorname{std}(w)$ give the same values $p_i,s_i$. Hence $w$ is $M_k$-prolific if and only if $\operatorname{std}(w)$ is. Also $W_j\le w$ if and only if $W_j\le\operatorname{std}(w)$: a part $2$ of $W_j$ must map to a part $\ge2$ of $w$, which $\operatorname{std}$ keeps as $2$, and $\operatorname{std}(w)\le w$ entry by entry.

\section{Every prolific composition contains a \texorpdfstring{$W_j$}{Wj}}
\begin{lemma}[combinatorial lemma]\label{lem:comb}
Let $k\ge1$, $M\ge3$, and $x_1<\dots<x_M$ be integers. Write $d(i,j)=x_j-x_i-1$. Suppose
\begin{itemize}
\item[(H1)] $d(i,j)\ge k$ for some $2\le i<j\le M$;
\item[(H2)] $d(1,M-1)\ge k$.
\end{itemize}
Then either
\begin{itemize}
\item[(G1)] $d(i,j)\ge k$ and $d(j,l)\ge k$ for some $1\le i<j<l\le M$; or
\item[(G2)] $\min(d(i,j),d(l,m))+d(j,l)\ge k-1$ for some $1\le i<j<l<m\le M$.
\end{itemize}
\end{lemma}
\begin{proof}
If $M=3$, then (H1) forces $i=2$, $j=3$, and (H2) is $d(1,2)\ge k$, so $(1,2,3)$ gives (G1). Let $M\ge4$ and suppose that neither (G1) nor (G2) holds. Put $a=d(1,2)$, $b=d(2,M-1)$, and $z=d(M-1,M)$. Failure of (G2) for $(1,2,M-1,M)$ gives $\min(a,z)+b\le k-2$. But (H2) gives $a+b+1=d(1,M-1)\ge k$, so $a+b\ge k-1$. Hence $z<a$, for otherwise $a+b\le k-2$. Then $z+b\le k-2$.

Take a witness $i<j$ for (H1), with $i\ge2$. If $j\le M-1$, then $b=d(2,M-1)\ge d(2,j)\ge d(i,j)\ge k$, since $x_2\le x_i$. This contradicts $z+b\le k-2$. So $j=M$. Also $d(M-1,M)=z\le k-2<k$, so $i\ne M-1$, that is, $i\le M-2$. Now
\[d(i,M)=d(i,M-1)+z+1\ge k\]
gives $d(i,M-1)\ge k-z-1$. Since $x_2\le x_i$, we get $b\ge d(i,M-1)\ge k-z-1$, so $z+b\ge k-1$, contradicting $z+b\le k-2$.
\end{proof}

\begin{lemma}\label{lem:contains}
If a binary word $v$ satisfies (C1) and (C2), then $W_j\le v$ for some $0\le j\le k$.
\end{lemma}
\begin{proof}
Put $M=L-2\ge3$ and $x_i=u_{i+1}$ for $1\le i\le M$, so $d(i,j)=u_{j+1}-u_{i+1}-1$. From (C1), with witness $a<b<c<d$, the pair $i=b-1$, $j=c-1$ satisfies $i\ge2$ and $d(i,j)=u_c-u_b-1\ge k$, since $b\ge3$ and $c\le L-1$. And $d(1,M-1)=u_{L-2}-u_2-1\ge k$ is (C2). So Lemma~\ref{lem:comb} applies.

In case (G1), let $z_2=x_i$, $z_3=x_j$, $z_4=x_l$. Take $z_1=u_1<z_2$ and $z_5=u_{l+2}>z_4$, which exist since $i+1\ge2$ and $l+1\le L-1$. Then $z_3-z_2-1\ge k$ and $z_4-z_3-1\ge k$. Embed $W_k$ in $v$: position $1$ for the first $1$, $z_1,z_2$ for $2,2$, any $k$ positions between $z_2$ and $z_3$ for $1^k$, $z_3$ for $2$, any $k$ positions between $z_3$ and $z_4$ for $1^k$, $z_4,z_5$ for $2,2$, and a position after $z_5$ for the last $1$, which exists since $z_5\le n-1$.

In case (G2), let $y_2=x_i$, $y_3=x_j$, $y_4=x_l$, $y_5=x_m$, $y_1=u_1$, and $y_6=u_{m+2}$. These exist and increase, since $m+1\le L-1$. Put $s=\min(k-1,d(i,j),d(l,m))$. Then $s\le d(i,j)$, $s\le d(l,m)$, and $k-1-s\le d(j,l)$: if $\min(d(i,j),d(l,m))\ge k-1$ then $s=k-1$ and the last claim is $0\le d(j,l)$; otherwise $s$ is that minimum and the claim is (G2). Embed $W_s$ in $v$: position $1$ for the first $1$, $y_1,\dots,y_6$ for the six $2$'s, $s$, $k-1-s$, and $s$ positions in the three gaps for the blocks of $1$'s, and a position after $y_6$ for the last $1$.
\end{proof}

\section{The minimal prolific compositions}
\begin{lemma}\label{lem:Wpro}
Each $W_j$, $0\le j\le k$, is $M_k$-prolific.
\end{lemma}
\begin{proof}
Let $0\le j\le k-1$. Then $W_j$ has length $n=k+7+j$, and its positions with part $2$ are $2,3,4+j,k+4,k+5+j,k+6+j$. All lie in $[2,n-1]$, so $U(W_j)$ is this list, in order, and $L=6$. For (C1) take $a=2,b=3,c=5,d=6$: $u_c-u_b-1=(k+5+j)-(4+j)-1=k$. For (C2), $u_{L-2}=u_4=k+4=u_2+k+1$.

Let $j=k$. Then $W_k$ has length $n=2k+7$, and its positions with part $2$ are $2,3,k+4,2k+5,2k+6$. So $U(W_k)$ is this list and $L=5$. For (C1) take $a=2,b=3,c=4,d=5$: $u_c-u_b-1=(2k+5)-(k+4)-1=k$. For (C2), $u_{L-2}=u_3=k+4=u_2+k+1$.

Lemma~\ref{lem:crit} now gives the claim.
\end{proof}

\begin{lemma}[antichain]\label{lem:anti}
If $0\le j<i\le k$, then $W_i\not\le W_j$ and $W_j\not\le W_i$.
\end{lemma}
\begin{proof}
For $j\le k-1$, the gaps between consecutive $2$'s in $W_j$ are $0,j,k-1-j,j,0$, and $|W_j|=k+13+j$, $\ell(W_j)=k+7+j$. For $W_k$ the gaps are $0,k,k,0$, and $|W_k|=2k+12$, $\ell(W_k)=2k+7$.

Suppose first that $i\le k-1$. Both words have six $2$'s. If $W_i\le W_j$, the six $2$'s of $W_i$ must map in order onto the six $2$'s of $W_j$. The $i$ ones between the second and third $2$'s of $W_i$ then need $i$ distinct positions between the second and third $2$'s of $W_j$, but there are only $j<i$. Impossible. If $W_j\le W_i$, the same argument with the middle gap gives $k-1-j\le k-1-i$, impossible since $j<i$.

Suppose now that $i=k$. If $j\le k-2$, then $|W_j|=k+13+j\le2k+11<2k+12=|W_k|$, but $W_k\le W_j$ would give $|W_k|\le|W_j|$. Impossible. If $j=k-1$, then $|W_k|=|W_{k-1}|=2k+12$, but $\ell(W_k)=2k+7\ne2k+6=\ell(W_{k-1})$, contradicting the size lemma in Section~2. And $W_j\le W_k$ is impossible since $W_j$ has six $2$'s and $W_k$ has five.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Each $W_j$ is $M_k$-prolific by Lemma~\ref{lem:Wpro}. Each $W_j$ is minimal: if $z<W_j$ were $M_k$-prolific, then $\operatorname{std}(z)$ would be $M_k$-prolific, so by Lemmas~\ref{lem:crit} and \ref{lem:contains} some $W_i\le\operatorname{std}(z)\le z<W_j$. If $i\ne j$ this contradicts Lemma~\ref{lem:anti}; if $i=j$ it contradicts $W_j\le z<W_j$.

Conversely, let $v$ be $M_k$-prolific. Then $\operatorname{std}(v)$ is $M_k$-prolific, so some $W_j\le\operatorname{std}(v)\le v$. If $v$ is minimal and $v\ne W_j$, then $W_j<v$ with $W_j$ prolific, a contradiction. So $v$ is one of the $W_j$.

The $W_j$ are distinct: for $j\le k-1$ the lengths $k+7+j$ are distinct, and $W_k$ has five $2$'s while $W_{k-1}$ has six. Hence there are exactly $k+1$ of them.
\end{proof}

\begin{corollary}\label{cor:allr}
For every $r\ge0$ there is a composition $u$ with exactly $r$ minimal $u$-prolific compositions; hence Conjecture~1 holds.
\end{corollary}
\begin{proof}
For $r\ge2$ take $k=r-1$ in Theorem~\ref{thm:main}. For $r=0$ take $u=2$. Then $\occ(2,v)=\sum_i\binom{v_i}{2}$, and inserting a new part $1$ does not change it, since $\binom{1}{2}=0$. So no $v$ is $2$-prolific, and $\MinPro(2)$ is empty. For $r=1$ take $u=1$. Then $\occ(1,v)=|v|$, and every proper extension has larger size, so every $v$ is $1$-prolific. The composition $1$ is prolific, and every $v\ne1$ has $1<v$ with $1$ prolific. So $\MinPro(1)=\{1\}$.
\end{proof}

\section{Formalization}
\begin{sloppypar}
Theorem~\ref{thm:main} and Corollary~\ref{cor:allr} are formalized in Lean~4 \cite{lean} with Mathlib \cite{mathlib}. Our files are \path{Proofs/PrComb.lean}, \path{Proofs/PrDefs.lean}, \path{Proofs/PrCrit.lean}, and \path{Proofs/PrMain.lean} in the directory \path{prolific-compositions} of the repository
\end{sloppypar}
\begin{center}
\url{https://github.com/wray-lee/oeis-conjectures-lean}\\
{\small commit \texttt{595d3ad503541fd217e0d38f23497afb80408582}}
\end{center}
\begin{sloppypar}\noindent
They depend on \path{google-deepmind/formal-papers-2019} (commit {\small\texttt{3345dc9d42e49acc6b62889c2b99f7de6d555683}}). The file \path{Proofs/Check/PrMain.lean} prints the axioms: only \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}. There is no \texttt{sorry}, \texttt{native\_decide}, or custom axiom. The main definitions and statements are as follows, with some symbols written in ASCII. They are in the namespace \texttt{Prol}. Positions in $U$ are 0-indexed in Lean.
\end{sloppypar}
{\small
\begin{verbatim}
def Crit (k : Nat) (v : Comp) : Prop :=
  (exists b c : Nat, 2 <= b /\ b < c /\ c + 2 <= (U v).length /\
    uAt v b + k + 1 <= uAt v c) /\
    5 <= (U v).length /\ uAt v 1 + k + 1 <= uAt v ((U v).length - 3)

theorem isProlific_familyM_iff_crit (k : Nat) (hk : 1 <= k) (v : Comp) :
    IsProlific (familyM k) v <-> Crit k v

lemma card_minProlific_familyM {k : Nat} (hk : 1 <= k) :
    (minProlific (familyM k)).card = k + 1

theorem albertTannock : AlbertTannockProlificConjecture
\end{verbatim}
}
\begin{sloppypar}
Here \texttt{familyM k} is $M_k$, \texttt{W k j} is $W_j$, and \texttt{minProlific} is $\MinPro$ as a finite set. The other main results are \texttt{comb\_lemma} in \path{Proofs/PrComb.lean}; \texttt{isProlific\_iff\_gap} in \path{Proofs/PrCrit.lean}, which is Lemma~\ref{lem:gap}; and \texttt{crit\_exists\_W}, \texttt{isProlific\_W}, \texttt{W\_eq\_of\_compLe}, \texttt{isMinimalProlific\_W}, and \texttt{minProlific\_familyM\_eq\_image} in \path{Proofs/PrMain.lean}, which give Lemmas~\ref{lem:contains} to \ref{lem:anti} and Theorem~\ref{thm:main}. The theorem \texttt{exists\_card\_minProlific\_eq} is Corollary~\ref{cor:allr}, and \texttt{albertTannock} turns it into Conjecture~1 through \texttt{albertTannockProlificConjecture\_iff} of \cite{fp}.
\end{sloppypar}

\section*{Acknowledgments}
This note and the accompanying Lean formalization are primarily AI-generated (produced with Claude, Anthropic) under the direction of the responsible person, Yufeng Liu (Hokkaido University, ORCID \texttt{0009-0006-8032-7848}); no human author is claimed.

\end{document}